\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\author{Tae Coshida\\[-1pt]{\small Independent Researcher}\\[-2pt]{\small\href{https://orcid.org/0009-0005-8592-8389}{ORCID 0009-0005-8592-8389}}}
\date{\small Second edition \(\cdot\) 28 December 2026 \(\cdot\) Preprint}
\usepackage{microtype}
\usepackage{booktabs}
\hypersetup{pdfauthor={Tae Coshida},pdfdisplaydoctitle=true,pdftitle={One homology deck for any finite list of finite abelian groups}}
\newcommand{\shortname}{One homology deck, many groups}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Deck}{\mathcal D}
\newcommand{\M}{M_2^{\mathrm{deck}}}
\newcommand{\HH}{\widetilde H}
\title{One homology deck for any finite list\\ of finite abelian groups}
\begin{document}
\maketitle
\begin{abstract}
For each size of a nonempty proper vertex subset of a simplicial complex,
record the multiset of graded reduced integral homology groups of the induced
subcomplexes, forgetting the vertex labels and the correspondences
between subsets. We prove that any finite nonempty list of finite abelian groups
can occur as the first homology of rational two-dimensional trees with
one common record. For $s$ cyclic factors with a total budget of $B$
binary digits, $1+5s+9B$ vertices suffice. In particular, on
$36t^2+37t+1$ vertices one record admits $2^t$ group types of the
same order, even after specifying the kernel sizes of multiplication
by $2,4,\ldots,2^t$. Every proper induced subcomplex in the construction
has torsion-free homology. For each $n\ge22$, a single such record on
$n$ vertices admits at least $2^{\lfloor(n-2)/5\rfloor}-1$ distinct
cyclic groups. The construction separates two requirements. Conditional
exchanges of vertices preserve the distribution of triangle counts,
while every nonzero relation among triangle boundaries modulo a prime
must use every vertex.
\end{abstract}

\section{What the deck remembers}

A \emph{rational $2$-tree} on $[n]=\{1,\ldots,n\}$ has the complete
graph as its $1$-skeleton, has dimension two and has vanishing reduced
rational homology. These are the two-dimensional members of the family
studied by Kalai \cite{Kalai}. Their integral first homology can be
nontrivial. How much can one learn about it from all proper induced
subcomplexes if only the homology of each subcomplex is retained?

For $S\subseteq[n]$ let $X[S]$ contain exactly the faces of $X$ contained
in $S$. Write $[G]$ for an isomorphism type, respecting the grading
when present. Define
\[
 \Deck_j(X)=\{\!\{[\HH_*(X[S];\Z)]: |S|=j\}\!\},\qquad
 \Deck(X)=(\Deck_j(X))_{1\le j<n}.
\]
The braces denote a multiset. The deck omits inclusion data, labels and
matching across sizes. Keeping labels would change the question
completely: for $n>3$, each labeled triple reveals whether it is a
triangle through its first homology. We also do not ask for isomorphic
vertex-deleted subcomplexes, as in combinatorial reconstruction.

\begin{theorem}\label{many}
Given any finite nonempty list of finite abelian groups, for every sufficiently large $n$ there are
rational $2$-trees on a common set of $n$ vertices, all with the same deck, whose
first homology groups realize the list. All their nonempty proper
induced subcomplexes have torsion-free integral homology.
\end{theorem}

Here is a uniform size bound. We allow a cyclic factor of order one.
\begin{theorem}\label{quant}
Fix $s\ge1$, integers $k_i\ge1$ for $0\le i<s$, and $B=\sum_i k_i$.
For every
\[
 n\ \ge\ 1+5s+9B,
\]
there is a single deck of rational $2$-trees on $n$ vertices realizing
every group $\bigoplus_{i=0}^{s-1}\Z/D_i\Z$ with $1\le D_i<2^{k_i}$.
All proper cards are torsion-free.
\end{theorem}

For comparison, the first version \cite{first} required $k_i\ge2$ and
$1+s+14B+\min\{12s(s-1),6m\}$ vertices, where $m$ is the least power
of two at least $16s$. The saving on that range is at least $6s$.
For two two-bit factors the sufficient size drops from 83 to 47.
A one-bit slot can only encode the trivial group. The improvement
comes from routing each sum through all the digits in a single path.
The path records a digit of its own word once and reads each foreign
digit twice with opposite signs. The two readings cancel in the group
presentation but remain distinguishable in the boundary matrix.

To count all possible groups for a fixed deck, write
\[
 \M(n)=\max_{\mathcal A}\#\{[H_1(X;\Z)]: X\text{ a rational $2$-tree on }
 [n],\ \Deck(X)=\mathcal A\}.
\]
\begin{theorem}\label{cyc}
One deck realizes all cyclic orders $1\le D<2^k$ with torsion-free proper
cards when $k\ge2$ and $n\ge6k+2$, or when $k\ge4$ and $n\ge5k+2$.
Consequently
\[
 \M(n)\ge 2^{\lfloor(n-2)/5\rfloor}-1\qquad(n\ge22).
\]
\end{theorem}

\begin{corollary}\label{hidden}
For $t\ge1$ and $n\ge36t^2+37t+1$ a single deck with torsion-free
proper cards realizes $2^t$ pairwise nonisomorphic groups $G$ satisfying
\[
 |G|=2^{4t^2},\qquad |\ker(2^h:G\to G)|=2^{2th}\quad(0\le h\le t).
\]
Here the endomorphism is multiplication by $2^h$.
\end{corollary}

\paragraph{Relation to earlier constructions.}
Newman \cite{Newman} constructs small complexes with prescribed torsion
using binary expansions, and Booms, Erman and Yang \cite[Section 3]{BEY}
give related constructions for flag complexes. Our objective is to
vary a group while keeping the entire deck fixed. We make no claim of
an optimal vertex cost for realizing one group.

The simultaneous realization theorem in \cite[Theorem 2.1]{Coshida}
controls a common intersection and choices of exchanged faces. Its
construction illustrates why the deck requirement is additional.
In dimension two, take a fixed input with a nontrivial target group and
a sufficiently large vertex set. The direct program uses a bounded
prefix for this input. At a vertex unused by the program, the incident
nonroot edges are eliminated by root triangles and no nonroot triangle
uses that vertex. Deleting it retains the same reduced presentation,
hence the same torsion. Such padding cannot give torsion-free proper
cards. In the construction below even a vertex added to increase the
size occurs in the support of every nonzero modular relation. In turn,
we do not prescribe the intersection or minimize exchange distances.

For the hypergraph of triangles the joint counts of subset size and
number of induced triangles are the coefficients of the vertex-induced
subhypergraph polynomial studied in \cite[(2.2)]{Tadesse}. We will
ensure that these counts suffice for our deck. For a different,
stronger observation involving vertex-deleted hypergraphs and for
Kocay's examples, see \cite{CO}.

\section{A criterion for torsion-free cards}
Choose a root $o$. Project the integral cycle lattice of the complete
graph onto its nonroot edge coordinates. This is an isomorphism:
a cycle supported on the star at $o$ vanishes, and the formal boundary
of $ouv$ gives the unit vector of $uv$. The triangle used for this
argument need not be a face. The same argument works over any field.

Write $[uv]=-[vu]$ for the oriented generator of a nonroot edge.
The triangles $ouv$ and $uvw$ impose, respectively,
\[
 [uv]=0,\qquad [uv]+[vw]=[uw].
\]
The cokernel of the projected boundary map is $H_1$, and its kernel
is $H_2$. We specify a collection of \emph{retained} nonroot edges.
For every other nonroot edge $uv$ include $ouv$, eliminating $[uv]$.
We call these the ordinary root triangles.
Any further root triangles will be specified explicitly. All edges are
present throughout. Only the triangles specified are included.

\begin{lemma}\label{support}
Suppose there are $\binom{n-1}{2}$ triangles and $H_1(X;\Z)$ is finite.
Then $X$ is a rational $2$-tree. Its proper cards are torsion-free if
and only if for each prime $\ell$ every nonzero relation over $\F_\ell$
among the triangle boundaries has support meeting every vertex.
Here the support is the union of triangles with nonzero coefficient.
Under this condition, for $1\le |S|=j<n$ the only possibly nonzero
reduced integral homology is
\[
 \HH_1(X[S];\Z)\cong\Z^{\binom{j-1}{2}-f_X(S)},\qquad
 f_X(S)=\#\{\text{triangles contained in }S\}.
\]
\end{lemma}
\begin{proof}
The full projected matrix is square with finite cokernel, so its
columns are independent over $\Q$. Since the complex has dimension
two, this proves rational acyclicity together with connectivity.

Fix $S$ and choose any root $r\in S$, which need not equal $o$.
Projection $P_r$ on the nonroot edge coordinates identifies
$Z_1(K_S;\Z)$ with $\Z^{\binom{j-1}{2}}$ by the star argument above,
where $K_S$ is the complete graph on $S$. If $M_S=P_r\partial_2^{X[S]}$,
then
\[
 H_1(X[S];\Z)=Z_1(K_S;\Z)/\operatorname{im}\partial_2^{X[S]}
 \cong \operatorname{coker} M_S,\qquad
 H_2(X[S];\Z)=\ker M_S .
\]
A rational relation among the columns would be a relation of actual
triangle boundaries, since $P_r$ is injective on cycles. Extending its
triangle coefficients by zero gives the same boundary relation on the
full complex. Thus $M_S$ has full column rank. In particular $H_2=0$,
and the nonempty complete graph gives $\HH_0=0$.

There are $f_X(S)$ nonzero Smith entries. A prime divides one of them
exactly when the column rank drops modulo that prime. Again the
projection is injective on cycles over the field, so this is precisely
a nonzero boundary relation supported in $S$. Such a relation extends
by zero. Conversely a relation of actual boundaries missing a vertex
is a relation on its deletion, since every triangle in its support
lies there. This compares relations, without asserting injectivity on
homology or identifying two different root projections. It applies
also when the omitted vertex is $o$. Subtracting the number of
columns from the number of rows gives the asserted free rank.
\end{proof}

\section{Binary digits with a common triangle-count distribution}

\paragraph{A digit.}
Use different vertices $a,b,c,d,z$ at each digit. There is a set
$Z$ of readout vertices containing $z$. For now one may take $Z=\{z\}$.
Any extra readout vertices lie outside all digit vertex sets. For a bit $\epsilon=0$ put $(H,J)=(c,d)$ and for $\epsilon=1$
put $(H,J)=(d,c)$. Retain the edges with generators
\[
 \begin{gathered} p=[cd],\quad R=[ab],\quad A_H=[aH],\quad B_J=[bJ],\\
 L_u=[au],\quad X_c(u)=[cu],\quad X_d(u)=[du]\quad(u\in Z).\end{gathered}
\]
Include the triangles
\[
 abc,\quad abd,\quad cdz,\qquad acu,\quad adu,\quad abu\quad(u\in Z),
\]
where $abc,abd,cdz$ are fixed faces of the digit, independent of $u$.
All faces are unordered subsets. The first two contain $a,b$ with a
digit endpoint, the third contains neither private vertex, and each
remaining face contains a readout and at least one private vertex.
These are distinct, including at $u=z$. Set $A_h=[ah]$ and $B_h=[bh]$
for $h=c,d$. Since $B_H=A_J=[bu]=0$, the relations read
\[
 R+B_h=A_h,\qquad A_h+X_h(u)=L_u,\qquad
 R=L_u,\qquad X_c(z)-X_d(z)=p .
\]
It follows that $A_H=R$, $B_J=-R$, $X_H(u)=0$ and $X_J(u)=R$.
Thus $R=-p$ for a zero bit and $R=p$ for a one bit. In particular
\begin{equation}\label{bit}
                X_c(u)=\epsilon p\qquad(u\in Z).
\end{equation}
All eliminations have unit coefficients. The $4+3|Z|$ variables and
$3+3|Z|$ relations leave one free generator $p$.

\paragraph{Doubling.}
Here $C,D$ are local vertex names. For consecutive digits with endpoints $c,d$ and $C,D$, respectively,
use a vertex $w$. The edges $cC,dD,cw,dw$ must be eliminated. Retain
$dC,cD,wC,wD$ and include
\[
             cdC,\quad cdD,\quad Cdw,\quad wcD,\quad CwD .
\]
For $cdC$ we have $p+[dC]=[cC]=0$, so $[Cd]=p$.
Likewise $[cD]=p+[dD]=p$. The next two give $[Cw]=[wD]=p$,
and the last gives $[CD]=2p$. In each word, use this step between
successive digits in increasing order of significance, without wrapping
around. The new generator is solved for with coefficient one, even
in characteristic two.

\begin{lemma}\label{swap}
Suppose that no further nonroot face uses $a,b$ of any digit and
that both edges from each nonroot vertex outside
$\{a,b,c,d\}\cup Z$ to $a,b$ are eliminated. Then changing any
selection of bits in the constructions below preserves
the multiset of $f_X(S)$ at each subset size.
\end{lemma}
\begin{proof}
The private vertices $a,b$ occur outside their digit only in symmetric
pairs of ordinary root triangles. For each changed digit interchange
the membership of $a,b$ in $S$ precisely when $o\in S$ and exactly one
of $c,d$ belongs to $S$. This is a size-preserving involution because
the triggering data are unchanged. In particular, each $obu$ is
an ordinary root triangle, present for both bits because $bu$ is
eliminated. The triangle $abu$ is a different, nonroot face.

The only faces that change with the bit are the pair $oaJ,obH$.
Their contributions match under the interchange. Without a trigger, either the root is absent or $I_c=I_d$, so
the two root contributions are respectively zero or
$(I_a+I_b)I_c$ for either bit. When triggered, the combined
contribution of $acu,adu,obu$ is $(I_a+I_b)I_u$, where $I$ denotes
membership. Each of $abu,abc,abd$ uses both private vertices. For a nonroot vertex outside $\{a,b,c,d\}\cup Z$, both edges to $a,b$
are eliminated. The corresponding ordinary root faces thus occur in
pairs, or in all four combinations between two private pairs. The edge
$ab$ is retained, and no later list, ear or doubling uses $a,b$.
This accounts for all their incident triangles. Hence simultaneous interchanges
preserve the count. The rule depends on $S$ and need not induce
a simplicial isomorphism. When Lemma~\ref{support} applies on both
sides, the matched cards have only one possibly nonzero reduced group,
free of the same rank. This proves equality of graded decks in that
case.
\end{proof}

\section{A single cyclic group}
\begin{proof}[Proof of Theorem~\ref{cyc}]
Write $D=\sum_{i=0}^{k-1}\epsilon_i2^i>0$. Use one digit per bit with
$Z_i=\{z_i\}$. Besides the root take a center $q$. Form a cyclic list
by concatenating the blocks below in order of increasing $i$.
Indices in the table are taken modulo $k$, but there are only $k-1$
doubling steps.
\begin{center}
\begin{tabular}{@{}llll@{}}
\hline
Range & Doubling vertex $w_i$ & Block $i$ & Base size\\
\hline
$k\ge2$ & fresh for each $i$ & $(d_i,w_i,c_i,z_i)$ & $6k+2$\\
$k\ge4$ & $z_{i-1}$ & $(c_i,z_i,d_{i+3})$ & $5k+2$\\
\hline
\end{tabular}
\end{center}
In the first row $w_{k-1}$ is also included. Insert any extra vertices
immediately after $z_0$. Retain all spokes $qv$ to list vertices and
add the triangle $qvv'$ for each consecutive pair including the closing
pair. Add $oqc_0$ to set $[qc_0]=0$.

\paragraph{Incidences.}
The only retained edges along the list are $c_i z_i$. For the first
row, the two edges at $w_i$ along the list and $z_i d_{i+1}$ are all
eliminated. In the second row, the index offsets from $z_j$ to digit
endpoints are $0$ for its own digit, $1$ for required zero edges of
doubling, $2$ for possible retained edges of doubling, and $3$ for the
outgoing zero edge of the list. These are distinct for $k\ge4$.
The step $d_{i+3}c_{i+1}$ has offset $-2$, neither zero nor adjacent.
To see this at the endpoint $k=4$, the list before padding is
\[
 c_0,z_0,d_3,\ c_1,z_1,d_0,\ c_2,z_2,d_1,\ c_3,z_3,d_2.
\]
The only retained doubling edges between a $d$ and a $c$ are
$d_i c_{i+1}$ and $c_i d_{i+1}$ for $0\le i<k-1$. In contrast,
the retained edges of offset two have type $z$ to $c$ or $z$ to $d$,
namely $z_{i-1}c_{i+1}$ and $z_{i-1}d_{i+1}$. Hence equality of
offsets modulo four does not cause a coincidence of edges.
The $d_{i+3}$ occur once each. Inserting vertices replaces a zero step
by zero steps. The two doubling triangles without $w_i$ are distinguished
by their consecutive digits and repeated digit. Of the three using
$w_i$, two span those digits and one contains both next endpoints.
In the second row $z_{i-1}\ne z_{i+1}$, so this last triangle is also
distinct from the digit triangles. The remaining new faces use $q$.

\paragraph{Presentation.}
For a list of length $L$, the numbers of variables and relations after
ordinary root eliminations are
\[
          7k+4(k-1)+L,\qquad 6k+5(k-1)+L+1 .
\]
They agree for every $L$, including after padding. Each ordinary root
triangle accounts for one more generator and one more relation, so the
total number of triangles is $\binom{n-1}{2}$. Starting at the fixed
spoke, solve $[qv']=[qv]+[vv']$ around the list. Only the closing
relation remains after eliminating the spokes. By \eqref{bit} it is
\[
          0=\sum_{\rm list}[vv']=\sum_i\epsilon_i2^i p_0=D p_0 .
\]
Thus $H_1\cong\Z/D\Z$.

\paragraph{Support.}
In a modular relation, orient the list triangles consistently. Each
spoke except the fixed one equates the coefficients of consecutive
triangles. Cutting the cycle at the fixed spoke leaves a connected
chain, so these coefficients all equal $\lambda$. If $\lambda=0$,
the fixed spoke and the unit eliminations for the digits and doublings
leave no relation, and the ordinary root columns are independent.
Thus a nonzero relation uses the center and the entire list.

For each digit, orient the relations from $acz,adz$ as
$A_h+X_h(z)-L_z=0$ and the one from $abz$ as $R+[bz]-L_z=0$
before eliminating $[bz]$. Neither $c_i z_i$ nor $d_i z_i$ belongs to
a doubling face, by the preceding offset check in the compact case
and by freshness of $w_i$ in the other case.
Adding the $cz,dz$ rows cancels the contribution from $cdz$.
The sum of the first two coefficients is therefore $\pm\lambda$.
The $az$ row forces a nonzero coefficient at $abz$, and $bz$ then
forces one at $obz$. This includes both private vertices and the root.
Lemma~\ref{support} and Lemma~\ref{swap} prove the common-deck claim
of Theorem~\ref{cyc}. Taking $k=\lfloor(n-2)/5\rfloor$ proves its bound.
\end{proof}

\section{One path per cyclic factor}
\label{paths}
Number the digits from $0$ to $B-1$, consecutively within each word
and in order of increasing significance. Write $i(t)$ for the owner
of digit $t$. All indices of digit pairs below are reduced modulo $B$,
and indices of word pairs modulo $s$. Doublings never wrap around.

\subsection{Vertices and readouts}
Besides $o$, use the following disjoint sets. Put $h=n-1-5s-9B$.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Role & Vertices & Number\\ \midrule
Digit and doubling & $a_t,b_t,c_t,d_t,z_t,w_t$ & $6B$\\
Readout pairs & $l_t,r_t$ & $2B$\\
Centers and hubs & $q_j,u_j$ & $2s$\\
Word pairs & $x_i,y_i$ & $2s$\\
Separators & one per digit, one per word, $h$ extra & $B+s+h$\\
\bottomrule
\end{tabular}
\end{center}
Use the digits of Section 3, including leading zeros, with
\[
 L_{tj}=l_{t+j},\quad R_{tj}=r_{t+j},\qquad
 Z_t=\{z_t\}\cup\bigcup_{j=0}^{s-1}\{L_{tj},R_{tj}\}.
\]
In particular the owner's auxiliary pair is included. For each $t$,
the pairs are distinct since $s\le B$. For fixed $j$ the pairs are a
permutation of the entire supply. Use $w_t$ to double to the next
digit of the same word when it exists. Even the last $w_t$ will occur
on every path. Writing $P_i$ for the first generator of word $i$,
the digit in position $b$ of this word now has $p_t=2^b P_i$.

\subsection{The paths and the two uses of a hub}
Call the vertices other than $o$, the private $a_t,b_t$, the centers
and the hubs the public vertices. For each $j$, order the separators
starting with the word separator of $j$. Immediately after each
separator insert the indicated string. In the digit rows suppress $t$
on $c,d,z,w$ and write $L=L_{tj}, R=R_{tj}$.
\[
\begin{array}{lll}
\toprule
\text{separator}&\text{string}&\text{sum of oriented steps inside}\\ \midrule
t,\ i(t)=j &(c,z,L,R,w,d)&[cz]=\epsilon_t p_t\\
t,\ i(t)\ne j &(L,c,R,z,w,d)&-[cL]+[cR]=0\\
\text{word }i &(x_i,y_{i+j})&0\\
\text{extra}&\text{empty}&0\\ \bottomrule
\end{array}
\]
Each public vertex occurs exactly once. Append $u_j$ after the last
string. For the resulting sequence $v_1,\ldots,v_M,u_j$ retain the
$M$ spokes $q_jv_b$, include $oq_jv_1$, and add the triangles
$q_jv_bv_{b+1}$ for $1\le b\le M$, where $v_{M+1}=u_j$.

Two further families of triangles complete the construction.
\begin{enumerate}
\item For each $i,j$ retain $x_i y_{i+j}$ and add $x_i u_i y_{i+j}$.
Both sides at the hub are eliminated. Thus the step has value zero,
but its triangle will force $u_i$ into the support of a relation.
\item For each $j$ order all centers as $q_{i_1},\ldots,q_{i_s}$ with
$i_1=j$. Retain every $q_i u_j$. Add
$q_{i_b}u_j q_{i_{b+1}}$ for $b<s$ and $o q_{i_s}u_j$.
All center-to-center edges are eliminated, so
\[
 [q_j u_j]=[q_{i_2}u_j]=\cdots=[q_{i_s}u_j]=0
\]
when $s>1$. For $s=1$ the root face alone gives the same endpoint.
\end{enumerate}
Complete the complex by the ordinary root triangles of Section 2.

\paragraph{Incidence check.}
The word bases are distinct since $(i,j)\mapsto(i,i+j)$ is bijective.
The spokes to public vertices, the center--hub edges and the word
bases have disjoint types. No step involving a separator or ending at
the terminal hub is retained as a step edge. Within a digit string,
the only retained steps are those displayed in the sum column.
Indeed $w_t$ has retained doubling edges only to the next digit,
$z_t$ has no retained edge to an auxiliary pair, and no edge between
two auxiliary vertices is retained. Readouts at different digits use
different digit endpoints. These facts also separate the triangles:
a path face has one center and at least one public vertex, whereas a
nonroot face in the chain of centers has two centers. Consecutive
pairs on each path are distinct. The word triangles have a hub and
two word vertices. The remaining nonroot faces are precisely the
digit and doubling faces. The extra root faces fix distinct retained
edges. Thus the recipe counts actual faces without multiplicity.

\subsection{The presentation and the support of relations}
\begin{proof}[Proof of Theorem~\ref{quant}]
Count retained variables minus relations after ordinary root
elimination. The digits contribute $B$ and the doublings $-(B-s)$.
Each word base and each center--hub edge has a corresponding equation
in the two families above. At each center the $M$ public spokes
give $M$ path equations and one initial condition. The net count
is $B-(B-s)-s=0$, giving $\binom{n-1}{2}$ triangles in all.

Solve the word bases and center--hub edges first. Along path $j$,
\[
 [q_jv_{b+1}]=[q_jv_b]+[v_bv_{b+1}],\qquad [q_jv_1]=0.
\]
The terminal value is zero. By the table and \eqref{bit}, the residual
equation is $D_jP_j=0$. Every preceding substitution had a unit pivot,
so this is an integral diagonal presentation of the required group.

Work now over $\F_\ell$ and orient each path consistently. At every
interior public spoke the two incident path coefficients agree, so
the whole path has one coefficient $\lambda_j$. The first spoke fixes
the coefficient of its root triangle up to sign. The last step uses
$q_j u_j$, which starts the chain through all centers. Along that
chain the center--hub rows propagate the coefficient up to sign,
including onto the terminal root triangle. No other path ends at
$u_j$. Each word base occurs in just one path and its own word
triangle, forcing the latter's coefficient up to sign as well.
If all $\lambda_j$ vanish, the remaining digit and doubling columns
are independent by their unit eliminations, and the ordinary root
columns are independent. Hence a nonzero relation has some
$\lambda_j\ne0$.

That path covers every public vertex. Its center chain covers every
center and the root, and its word bases force all hubs. It remains
to reach the private vertices at every digit. For an owned digit put
$v=z_t$. Adding the $c_tv,d_tv$ rows cancels $c_td_tz_t$ and leaves
one path contribution of value $\pm\lambda_j$. For a foreign
digit take $v=L_{tj}$. Only path $j$ uses $c_tv$ and none uses $d_tv$.
Indeed the auxiliary pairs for this digit are distinct, and reuse
at a different digit changes the endpoint. In either case orient
$a_tc_tv,a_td_tv$ as in Section 4. Their coefficients sum to
$\pm\lambda_j$. The $a_tv$ row therefore forces a nonzero coefficient
on $a_tb_tv$, reaching both private vertices. This argument holds
even in characteristic two. Lemma~\ref{support} now applies.
The paths, chains and word triangles never use private vertices
and are independent of the bits. Lemma~\ref{swap} supplies the
size-preserving matching of all proper cards.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{many}]
Write the groups as sums of cyclic factors. Pad the shorter lists with
factors of order one and take at least one column even for a list of
trivial groups. For each column choose $k_i\ge1$ large enough to encode
its largest order. This fixes one box of orders for the entire list. For every size above the bound choose its common
deck by Theorem~\ref{quant} once and for all. For each entry take a
witness from that deck for the corresponding tuple. Repeated entries
may use the same witness, since there is no distinctness condition.
\end{proof}

\section{What remains hidden at fixed order}
\begin{proof}[Proof of Corollary~\ref{hidden}]
For $x\in\{0,1\}^t$ put $b_i=i+x_i$ for $0\le i<t$.
Take two cyclic $2$-groups for each $i$, with orders
\[
                 2^{2t-b_i},\qquad 2^{2t+b_i}.
\]
Their direct sum over $i$ has the stated order. Every exponent is
at least $t$, giving $2^h$ kernel elements per factor for $h\le t$.
The elementary divisors recover the multiset of the $b_i$ by taking
absolute deviations of the exponents from $2t$ and halving each
multiplicity. Since $b_i\le i+1\le b_{i+1}$ whenever both occur,
sorting recovers the sequence and hence $x$.

For the two slots use lengths $2t-i+1$ and $2t+i+2$ respectively.
These cover both bit choices with strict inequality in
Theorem~\ref{quant}. Thus $s=2t$ and $B=t(4t+3)$, as required.
\end{proof}

For $t=1$ this gives $\Z/4\oplus\Z/4$ and $\Z/2\oplus\Z/8$
on one deck at every $n\ge74$. Both groups have four elements
annihilated by two. Multiplication by four distinguishes them.
The example illustrates why specifying a finite initial segment of
kernel sizes differs from specifying the entire sequence. The optimal
size for this ambiguity and the growth of $\log \M(n)$ remain open
in this construction.

\section*{Verification and provenance}
The Lean 4 development uses integral simplicial chains on complexes
with complete graph. In \href{https://github.com/taecoshida/lean-proofs/blob/8d1852c504878a0e2e5295384e2ead429bdfee87/multi/CommonFamily.lean}{\texttt{multi/CommonFamily.lean}},
the declarations in \texttt{OB.Rim.Joint} named
\texttt{rational\_family}, \texttt{simultaneous} and \texttt{hidden}
correspond to Theorems~\ref{many}, \ref{quant} and Corollary~\ref{hidden}.
The two ranges of Theorem~\ref{cyc} are treated in
\texttt{long/FullCyclic.lean} and \texttt{universal/CyclicDeck.lean}.
The formal proof cuts and restores columns and tests the response
at each vertex. The row argument above gives a direct account of
the support condition. The first version's bound is recovered by
\texttt{quantitative}. Reproduction uses \texttt{bash verification/multi.sh}
in the \href{https://github.com/taecoshida/lean-proofs/tree/8d1852c504878a0e2e5295384e2ead429bdfee87}{source snapshot} with Lean 4.37.1.

The research was human-directed. AI systems generated constructions,
proofs, formalizations and text and assisted with literature searches
and checks. This revision replaces the two layouts of \cite{first}
and adds the fixed-order result. The formal checks concern the encoded
statements. No human peer review is claimed.

\end{document}